\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=purple,filecolor=purple]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\XX}{\mathcal X}
\newcommand{\TT}{\mathcal T}
\newcommand{\DD}{\mathcal D}
\newcommand{\KK}{\mathcal K}
\newcommand{\UU}{\mathcal U}
\newcommand{\AAc}{\mathcal A}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\oddpart}{odd}
\allowdisplaybreaks
\hypersetup{pdftitle={Optimal Inverse Histories and Component Energies for the Collatz Map},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, Syracuse map, inverse histories, orbit components,
  well-ordered sets, Cantor--Bendixson derivatives, total variation}}
\title{\Large\bfseries\MakeUppercase{Optimal Inverse Histories and}\\
  \MakeUppercase{Component Energies for the Collatz Map}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Motivated by the constructions of the hyperreal and surreal numbers,
we ask what finite tables reveal about arbitrarily long Collatz
histories. For each odd endpoint $y$ we maximize the energy
$\log(y/(y-h))$ over histories of at most $n$ accelerated steps,
where $h$ is the affine intercept. Each positive increment gives
the mass of the unique winning start. Two adjacent tables, each
on one ternary period, determine the winning paths and masses.

The mass vectors have finite total variation in $\ell^1$. Grouping
intersecting paths yields arrays converging in $\ell^1$ to one
positive mass per orbit component. At a fixed time difference
(phase), the closure of the set of energy differences is well
ordered in $\R$. Allowing shorter histories preserves its derived
sets of orders $1$ through $\omega$. Comparing the phase minimum
with that for shorter histories identifies the starts that win at
every depth and gives their limiting masses.

A component has finitely many such permanent winners exactly when
it contains a cycle. A finite test on the cycle recovers them and
their exact masses. The row factors (exponentials of the increments)
then rotate along the cycle. In an escaping component the mass is
the supremum of the permanent winners' forward energies, attained
exactly when their phases have a least element.

The Collatz conjecture is equivalent to infinitely many strict
increases of the least nontrivial winning start. It is also
equivalent to infinitely many strict decreases of the largest
nontrivial row factor.
Lean~4 proofs cover all numbered mathematical statements.%
\footnote{See \texttt{optimal-histories} in \url{https://github.com/wyakun/collatz-papers}.}

\end{abstract}

\section{What can be recovered from two tables?}\label{sec:results}

At depth four the paths from $7$ and $9$ win at different endpoints.
They share four vertices, yet neither path has reached the fixed
point. At the next depth $7$ loses and $9$ still wins. How can one
recover a property of an entire orbit component from paths that
can disappear between successive tables?

The constructions of the hyperreal and surreal numbers suggested
a second question. Can the different ways of reaching an integer
reveal an order structure invisible in its numerical value alone?
We compare the energies of histories that reach the same endpoint.
Fixing the difference in arrival times gives a well-ordered set
of energy differences. Comparing its least element with the minimum
for shorter histories gives the limiting contribution at that time
difference. Summing these contributions recovers the energy of the
component. We use ordinary integers and the usual order and topology
of the real line throughout.

Let $\N=\{0,1,\ldots\}$ and let $\OO$ be the positive odd integers.
On $\OO$ put
\[
  a(x)=v_2(3x+1),\qquad Ux=\frac{3x+1}{2^{a(x)}},\qquad
  S_k(x)=\sum_{j<k}a(U^jx).
\]
Sums over $j<k$ start at zero. A history of $y$ is a pair $(x,k)$
with $x\in\OO$, $k\ge0$ and $U^kx=y$. Its gain $G_k(x)$,
intercept $h_k(x)$ and energy $E_k(x)$ satisfy
\begin{align}
 G_k(x)&=3^k2^{-S_k(x)},\qquad y=G_k(x)x+h_k(x),\label{eq:gain}\\
 \ell(x)&=\log\left(1+\frac1{3x}\right),\qquad
 E_k(x)=\sum_{j<k}\ell(U^jx)=\log\frac{y}{y-h_k(x)}. \label{eq:energy}
\end{align}
Indeed, the factors $\exp\ell(U^jx)$ multiply to $y/(G_k(x)x)$.
All logarithms are natural unless a base is given.

At a fixed endpoint $y$, maximizing $h$ is equivalent to maximizing
$E$, because $\log(y/(y-h))$ increases strictly with $h$ for $h<y$. Write
\[
 H_n(y)=\max_{\substack{0\le k\le n\\ U^kx=y}} h_k(x),\qquad
 V_n(y)=\log\frac{y}{y-H_n(y)}.
\]
The empty history has $h=E=0$. A history $(x,n)$ with $n\ge1$
sets a \emph{record} if $h_n(x)=H_n(y)>H_{n-1}(y)$, as in
\cite{records}. The maxima exist, and a strict increase has a unique
winner, by Lemma~\ref{lem:table} below.

Put $Y_0=\{1\}$. For $n\ge1$ and $y\in\OO$ set
\begin{equation}\label{eq:table}
 Y_n=\{1,3,\ldots,2\cdot3^n-1\},\qquad
 R_n(y)=\frac{y-H_{n-1}(y)}{y-H_n(y)},\qquad
 A_n=\sum_{y\in Y_n}\log R_n(y).
\end{equation}
A row is \emph{active} if $R_n(y)>1$. We display just the rows
in $Y_n$. For each active row in this period, give its winning
start $x$ the mass $\log R_n(y)=V_n(y)-V_{n-1}(y)$. Write $\mu_n$
for this measure and $\XX_n$ for its set of labels. Put $\mu_0=0$ and
$\XX_0=\varnothing$. At every positive depth the row at one gives
mass $\log(4/3)$ to the label one. The full-period identity
of \cite[Proposition~10.2]{records} expresses $A_n$ as the sum of
the masses of the displayed labels. We ask what happens when we
keep the labels and follow their paths.

\subsection{Reading a finite layer}\label{sec:reading}

Consider an active row $y$ with winning start $x$. We have
\[
     \frac{y-H_n(y)}{3^n}=2^{-S_n(x)}x.
\]
Thus $x$ is the odd part of a known dyadic rational. Here the odd
part of $2^a z$, for $a\in\Z$ and $z\in\OO$, means $z$.
Iterating $U$ gives the entire winning path. We store $H_{n-1}$
on $Y_{n-1}$ and $H_n$ on $Y_n$. Although each intercept table is
periodic, the factor in \eqref{eq:table} depends on the actual
endpoint $y$. Both residuals must therefore use the \emph{same}
integer $y$. Section~\ref{sec:prices} gives the rule for reading
the two tables as integer columns.

Here are three active rows at depth four.
\begin{center}
\begin{tabular}{@{}rrrl@{}}
\toprule
Endpoint $y$ & Start $x$ & Factor $R_4(y)$ & Path \\
\midrule
1 & 1 & $4/3$   & $1,1,1,1,1$\\
5 & 7 & $64/63$ & $7,11,17,13,5$\\
13 & 9 & $28/27$ & $9,7,11,17,13$\\
\bottomrule
\end{tabular}
\end{center}
Two different questions about this layer give different answers.
The smallest winning start other than one is $7$. The largest
factor away from one is $28/27$, attained by $9$.
Section~\ref{sec:four} verifies these assertions over the full layer.
The last two paths meet at $7$, one step out of phase. We would
lose this meeting if we compared vertices only at equal times.

Join two labels whenever their paths intersect, using all vertices
from time zero through time $n$. Take the connected components of
this finite graph. Index each group by the pair
\[
  (\text{least label in the group},\ \text{least visible return length}).
\]
The second entry is the smallest $b-a>0$ with $U^az=U^bz$ on
a path of the group, $0\le a<b\le n$. Use zero if no return is
visible. We call such a group \emph{unresolved}. Write $\tau_n(x)$
for the pair assigned to a displayed label $x$. For $t\in\N^2$ let
$\nu_n(t)$ be the sum of the masses assigned to $t$, with value zero
at unused coordinates.

The two paths from $7$ and $9$ contribute
$\log((64/63)(28/27))=\log(256/243)$ to $\nu_4((7,0))$.
Both starts eventually reach one. Thus an unresolved group can
belong to a component with a cycle.

\subsection{Component energies}

Two positive odd integers belong to the same \emph{component} if
their forward orbits meet. In a periodic component the unique cycle
$C$ has least period $r_C$ under $U$ and total division count $s_C$
in one turn. In any other component every orbit leaves each finite
set, since a repeated vertex would give a cycle. We call such a
component escaping. Define
\begin{equation}\label{eq:energies}
  L_C=s_C\log 2-r_C\log 3,\qquad
  F_D=\sup_{x\in D} E_\infty(x),\qquad
  E_\infty(x)=\sum_{j\ge0}\ell(U^jx)
  \quad(x\in D)
\end{equation}
for cycles $C$ and escaping components $D$. The supremum uses
one forward orbit at a time. We make no assumption that it is attained.

A \emph{permanent winner} is a start $x$ for which $(x,n)$ sets
a record for every $n\ge1$. We will show that every component
contains one. Name the component by its least permanent winner.
Use this name and the least period as its pair, with period zero
for an escaping component. Write $\tau(x)$ for the pair of the
component of $x$. Define $\nu$ by giving each such pair mass
$L_C$ or $F_D$, as appropriate, and all other pairs mass zero.
We use counting measure for all $\ell^1$ norms.

\begin{theorem}[Component recovery]\label{thm:recovery}
For $n\ge1$ the tables $H_{n-1}$ on $Y_{n-1}$ and $H_n$ on $Y_n$
determine $\mu_n$ and $\nu_n$. There is a summable
$f\colon\OO\to[0,\infty)$ with the following properties.
\begin{enumerate}
\item \emph{Labels.} We have
\[
   \sum_{n\ge0}\|\mu_{n+1}-\mu_n\|_1<\infty,\qquad
   \|\mu_n-f\|_1\longrightarrow0 .
\]
For each $x$, eventually $\mu_n(x)=f(x)$. Moreover $f(x)>0$
exactly at the permanent winners.
\item \emph{Components.} Each component has positive mass under
$f$. Its mass is $L_C$ for a component with cycle $C$ and $F_D$
for an escaping component $D$. In particular
\begin{equation}\label{eq:mainlimit}
 A_n\longrightarrow A_\infty=\log(4/3)
       +\sum_{C\ne\{1\}}L_C+\sum_{D\ {\rm escaping}}F_D<\infty.
\end{equation}
Each cycle is counted once.
\item \emph{Observed groups.} We have $\|\nu_n-\nu\|_1\to0$.
For each fixed pair $t$, at all sufficiently large depths,
\[
                  \nu_n(t)>0\quad\Longleftrightarrow\quad \nu(t)>0 .
\]
More precisely, let $\eps_n$ be the sum of $f(x)$ over the displayed
labels $x$ with $\tau_n(x)\ne\tau(x)$. Then
\begin{equation}\label{eq:misplaced}
    \|\nu_n-\nu\|_1\le \|\mu_n-f\|_1+2\eps_n,\qquad
    \eps_n\longrightarrow0 .
\end{equation}
\end{enumerate}
\end{theorem}

A fixed pair absent from the limit eventually disappears altogether,
as $(7,0)$ does when $7$ loses at depth five. At a pair of positive
limiting mass, presence stabilizes and mass converges. The depth
may depend on the pair. The first term of \eqref{eq:misplaced}
already accounts for missing labels.

For a given cycle, Theorem~\ref{thm:rotation} gives a finite test
that recovers all permanent winners in its component and their
exact masses. To locate the winners in either kind of component
we return to the question of order.

\subsection{Where the atoms occur}

Fix a base point $x\in\OO$. A source $z\in\OO$ has phase $i\in\Z$
if $U^nx=U^kz$ for some $n,k\ge0$ with $n-k=i$.
Use the logarithmic coordinate
\begin{equation}\label{eq:phase}
 t_i(z)=E_n(x)-E_k(z),\qquad
 3^i x\exp t_i(z)=2^{S_n(x)-S_k(z)}z .
\end{equation}
Two meetings at the same time difference can be extended to the
same base time. The additional costs along each common tail cancel,
so $t_i(z)$ is well defined. The second identity follows from
\eqref{eq:gain}--\eqref{eq:energy} and determines $z$ by taking the
odd part. Let $\TT_i$ be the set of these real numbers and $\TT_i^\times$
the subset with $3\nmid z$. Put
\begin{equation}\label{eq:closed}
 \DD_i=\overline{\TT_i},\qquad
 \KK_i=\overline{\bigcup_{j\ge i}\TT_j},\qquad
 c_i=\min\DD_i,\qquad q_i=\min\KK_i .
\end{equation}
Closures are taken in $\R$. A candidate at phase $i$ competes
at length $n-i$ when the base time is $n$. A phase $j>i$ then
corresponds to a strictly shorter path. Accordingly $c_i$ uses
only the prescribed length, whereas $q_i$ allows all shorter paths.

\begin{theorem}[Phase minima]\label{thm:phase}
Both closed sets in \eqref{eq:closed} are well ordered in the usual
order. Their minima are attained before closure. Their derived sets
agree at every positive order through $\omega$, as described in
Proposition~\ref{prop:derived}. At phase $i$ the minimum and
the corresponding share satisfy
\[
 q_i=\min\{c_i,q_{i+1}\},\qquad w_i=q_{i+1}-q_i .
\]
In particular $w_i>0$ if and only if $c_i<q_{i+1}$.
A positive share belongs to exactly one permanent winner at this
phase, the odd part of $3^i x e^{c_i}$, and equals its limiting mass.
A phase with zero share has no permanent winner. The shares sum
to the component energy, over any $r_C$ consecutive phases in a
periodic component and over all integer phases in an escaping component.
\end{theorem}

Here $q_{i+1}$ is the minimum over strictly shorter histories.
A tie prevents a record, which explains the strict inequality.
In the component of one all shares equal $\log(4/3)$. We make
no assertion that a zero share occurs.

In an escaping component, fix $i\in\Z$. The tail $(w_j)_{j\ge i}$
has a first positive term. If its winner is $p$, then
\[
      \sum_{j\ge i}w_j=E_\infty(p)
       =\max\{E_\infty(z):z\text{ has some phase }j\ge i\}.
\]
Thus each of these maxima is attained. Proposition~\ref{prop:tails}
determines when the supremum over the \emph{whole} component is
attained.

\subsection{Two extremal tests}

We mean by the Collatz conjecture that every positive integer reaches
one under $x\mapsto x/2$ for even $x$ and $x\mapsto3x+1$ for odd $x$.
Equivalently every $x\in\OO$ reaches one under $U$. For $n\ge1$ define
\[
 m_n=\min(\XX_n\setminus\{1\}),\qquad
 M_n=\max_{y\in Y_n,\ y>1}R_n(y),\qquad
 \Delta=A_\infty-\log(4/3).
\]

\begin{theorem}[Two extrema]\label{thm:extrema}
The sequence $m_n$ is nondecreasing, $M_n$ is nonincreasing, and
$1<M_n\le1+1/(3m_n)$. Each of the following conditions is equivalent
to the Collatz conjecture.
\begin{enumerate}
\item $\Delta=0$.
\item $m_{n+1}>m_n$ for infinitely many $n$.
\item $M_{n+1}<M_n$ for infinitely many $n$.
\end{enumerate}
If the conjecture holds, $m_n\to\infty$ and $M_n\to1$. If it fails,
both sequences are eventually constant.
\end{theorem}

Once $m_n$ is known, a strict increase can be tested at the single
endpoint $U^{n+1}m_n$, using histories of length at most $n$.
Proposition~\ref{prop:short} proves this reduction and
Corollary~\ref{cor:integer} gives the integer comparison. Computing
one row costs polynomial time in the depth and the bit length of
the endpoint. Finding the global minimum is a separate problem.

\subsection{Relation to earlier work}

For a prescribed word the least positive odd realization and its
endpoint were used in \cite[Lemma~2.1]{residues}. Here both
representatives matter. The endpoint specifies the row, while the
start identifies a label that can persist through subsequent
tables. We use the record comparison of \cite[Section~2]{records}.
That work studies digit laws in a band of division counts. The
full-period identity cited above needs no such restriction.
We study its individual summands at all depths. None of the
asymptotic digit laws or their Diophantine inputs is needed.

Weaver's inverse minimum \cite[Lemma~2]{ballot} orders affine
predecessors by their eventual size along a residue class. For
example, take depth one and $y\equiv1\pmod3$. All legal exponents
are even, so each nonempty inverse map has slope at least $4/3$.
The inverse minimum selects the empty word. Our maximum selects
$a=2$, with intercept $1/4$. The reciprocal-square moment of a ternary law in
\cite{occupation} detects divergent orbits while allowing further
cycles. The rational test in Section~\ref{sec:types} separates the
contributions of cycles and escape to the same sequence of tables.

Faulconer \cite{faulconer} gives an explicit bound on the total gap
of extra integer cycles using a computational verification range.
The fixed-denominator theorem of \cite[Theorem 1]{rational} already
implies finiteness of the sums in \eqref{eq:mainlimit}. At denominator
one it bounds the correction on all cycles together with one escaping
ray per remaining component. Its correction is zero at even inputs
and $\ell(x)$ at odd inputs. Passing to successive odd inputs thus
preserves the sum. Choose rays approaching the suprema in any
finite collection of components and then take the supremum over
finite collections. Our question is how a particular sequence of
finite tables recovers the individual masses and their locations.
We give a self-contained proof, with no verification range assumed.

In Section~\ref{sec:variation} we bound the mass of new labels by
comparing the last exponents of paths with the same parent row.
In Section~\ref{sec:geometry} we bring an infinite family of
comparisons to a common endpoint. The first argument gives
summability and the second gives exact stabilization.
Section~\ref{sec:minima} combines them to identify the limit.

\section{Records on one ternary period}\label{sec:records}

\subsection{The two representatives}

A gap word $A=(a_1,\ldots,a_n)$ has positive integer letters.
Let $S_0=0$, $S_j=a_1+\cdots+a_j$, $s=S_n$, and
\[
 C(A)=\sum_{j=0}^{n-1}3^{n-1-j}2^{S_j},\qquad
 G(A)=3^n2^{-s},\qquad h(A)=2^{-s}C(A).
\]
Appending $a$ replaces $h$ by $(3h+1)/2^a$. If $n>0$ then $C(A)$
is odd. We include the empty word with $G=1$ and $h=0$.

\begin{lemma}[The two periods]\label{lem:code}
The starts of $A$ are precisely the positive integers satisfying
\[
 3^nx+C(A)\equiv 2^s\pmod{2^{s+1}}.
\]
There is one such class. For its least positive member $X$ there
is a $Y\in Y_n$ such that the full set of start and endpoint pairs is
\[
 (X+2^{s+1}j,\ Y+2\cdot3^n j),\qquad j=0,1,\ldots .
\]
\end{lemma}
\begin{proof}
The equation $2^sy=3^nx+C(A)$ with $y$ odd gives the congruence.
Conversely the congruence supplies a positive odd $y$. If $A=aB$,
then $C(A)=3^{|B|}+2^a C(B)$, where $|B|$ denotes the length of
$B$. Reduction modulo $2^a$ gives $2^a\mid3x+1$. Cancel $2^a$
to obtain the equation for $B$ with starting point $(3x+1)/2^a$.
Induction from the empty word shows that this point is odd, so the
first exponent is exactly $a$. Also $x$ is odd. This proves the
converse.

The congruence has a unique solution class because $3^n$ is odd.
Shifting the start by $2^{s+1}$ increases the endpoint by $2\cdot3^n$.
If the endpoint for $X$ exceeded $2\cdot3^n$, subtract $2\cdot3^n$
from it. Every inverse step stays integral, since after $d$ inverse
steps the difference is a multiple of $2\cdot3^{n-d}$. The inverse
of a positive odd input under a legal exponent is again positive
and odd. This gives a smaller positive start, a contradiction.
\end{proof}

\subsection{The finite recursion}

\begin{lemma}[The table and its labels]\label{lem:table}
For $n\ge1$ and $y\in\OO$,
\begin{equation}\label{eq:bellman}
 H_n(y)=\max\left(\{0\}\cup
 \left\{\frac{3H_{n-1}(z)+1}{2^a}:
   1\le a\le n+2,\quad z=\frac{2^ay-1}{3}\in\OO\right\}\right).
\end{equation}
We have $0\le H_n(y)<y$ and $H_n(y)$ depends only on $y\bmod 3^n$.
If $3\nmid y$ then $H_n(y)\ge1/4$. When $H_n(y)>H_{n-1}(y)$
the maximum is attained by exactly one history and its length is $n$.
\end{lemma}
\begin{proof}
Induction on length gives $0\le h_k\le(3/2)^k-1$.
An endpoint divisible by three has no incoming step. Otherwise one
of $a=1,2$ gives an odd integral predecessor and an intercept at
least $1/4$. A last exponent $a\ge n+3$ gives intercept at most
\[
 \frac{3((3/2)^{n-1}-1)+1}{2^{n+3}}<\frac14.
\]
This leaves the finite maximum \eqref{eq:bellman} starting with
$H_0=0$, and all the entries are attained. Each intercept is
strictly below $y$ by \eqref{eq:gain}. Congruence of the endpoints
modulo $3^n$ gives the same legal exponents and congruent predecessors
modulo $3^{n-1}$. This proves periodicity by induction.

A strict increase rules out every shorter maximizing path. Two
maximizers of length $n$ would satisfy $2^{-s}x=2^{-s'}x'$.
Taking odd parts gives $x=x'$, which fixes the entire path.
\end{proof}

Periodicity of $H_n$ leaves a dependence on the size of $y$ in
$V_n(y)$. Thus we use the actual integers in $Y_n$ in \eqref{eq:table}.
A record word remains a record at every realization, by periodicity
at depths $n$ and $n-1$. Thus an actual record is displayed precisely
when its start is the least representative of its gap word. Equivalently,
\begin{equation}\label{eq:display}
 x\in\XX_n\quad\Longleftrightarrow\quad
 (x,n)\text{ sets a record and } x<2^{S_n(x)+1}.
\end{equation}

\subsection{Following a fixed start}

For an actual record with $y=U^nx$ put
\[
 b_n(y)=H_n(y)-H_{n-1}(y),\qquad
 g_n(x)=\frac{b_n(y)}{G_n(x)},\qquad
 f_n(x)=E_n(x)-V_{n-1}(y).
\]
Use $b_n$ on every row and set $g_n(x)=f_n(x)=0$ on nonrecords.
The functions $f_n$ are defined on all of $\OO$. The restriction to
least representatives is imposed only in $\mu_n$.

\begin{proposition}[Prefix and mass identities]\label{prop:prefix}
Every nonempty prefix of a record sets a record. For $n\ge1$,
\begin{align}
 0\le g_{n+1}(x)&\le g_n(x)\le1/3,\qquad
 f_n(x)=\log(1+g_n(x)/x)\le\ell(x),\label{eq:margin}\\
 \mu_n(x)&=\one_{\XX_n}(x)f_n(x),\qquad
 A_n=\sum_x\mu_n(x).\label{eq:support}
\end{align}
A label occurs on an interval of levels, possibly empty or infinite.
For each fixed $x$, eventually $\mu_n(x)=f_n(x)$.
At every positive depth the row $y=1$ has label one and mass
$\log(4/3)$.
\end{proposition}
\begin{proof}
A better prefix, or a shorter prefix with at least the same
intercept, would remain so after appending the common suffix.
Indeed, appending a suffix of gain $G$ multiplies intercept
differences by $G>0$ and multiplies both gains by $G$.
This gives the prefix assertion. Extend a best shorter competitor
for a prefix by one step to see that the normalized margin cannot
increase. Deleting the first step from a length $n$ word subtracts
$G_n(x)/3$ from its intercept. The resulting history is an available
shorter competitor, proving the bound on $g_n$.

On an active row $y-H_n(y)=G_n(x)x$, so its factor is
$1+g_n(x)/x$. The active rows and labels are in bijection, giving
\eqref{eq:support}. A losing start can never win again. While it
wins, the size cutoff in \eqref{eq:display} increases, so it can
enter only once. For fixed $x$ the cutoff eventually exceeds $x$
since $S_n(x)\ge n$.

Finally each step costs at most $\ell(1)$, and the constant path
at one realizes $n\ell(1)$ at depth $n$. The increment is
$\ell(1)=\log(4/3)$, and uniqueness applies.
\end{proof}

We may now put $f(x)=\lim_n f_n(x)$ by monotonicity.
The question whether an infinite sequence of strict wins can have
zero limiting margin will be settled in Section~\ref{sec:minima}.

\subsection{Integer prices and the two periods}\label{sec:prices}

The maximum intercept is periodic in the endpoint. A bound
on the division count tells us how many binary places to retain in
each row. For an odd $y$ define the \emph{price}
\begin{equation}\label{eq:scaled}
 p_k(y)=2^{3k}(y-H_k(y)).
\end{equation}
This scales the smallest residual $G_j(z)z$ among histories $(z,j)$
of $y$ of length at most $k$.

\begin{lemma}[Division counts and candidates]\label{lem:clocks}
If $(x,n)$ sets a record at $y$, $n\ge1$, then $s=S_n(x)$ satisfies
\begin{equation}\label{eq:clock}
 2^s\le4\cdot7^{n-1},\qquad n\le s<3n,\qquad
 0<\frac{2^s(y-H_{n-1}(y))}{3^n}-x\le1/3 .
\end{equation}
\end{lemma}
\begin{proof}
For the prefixes let $C_i=2^{S_i(x)}h_i(x)$. Each nonempty prefix
sets a record. Its endpoint is prime to three, so $h_i(x)\ge1/4$
by Lemma~\ref{lem:table}. Therefore
\[
 C_1=1,\qquad C_{i+1}=3C_i+2^{S_i(x)}\le7C_i\quad(1\le i<n).
\]
Apply $2^s\le4C_n$ and $4\cdot7^{n-1}<8^n$.
The difference in the last inequality of \eqref{eq:clock} is
exactly $g_n(x)$ from \eqref{eq:margin}.
\end{proof}

It follows by induction that all prices are positive integers.
We have $p_0(y)=y$. On an inactive row, $p_n(y)=8p_{n-1}(y)$.
On a record row with winning start $x$ and $s=S_n(x)$, we have
\begin{equation}\label{eq:decode}
 p_n(y)=3^n2^{3n-s}x,\qquad
 x=\oddpart(p_n(y)/3^n),\qquad s=3n-v_2(p_n(y)/3^n).
\end{equation}
In either case $R_n(y)=8p_{n-1}(y)/p_n(y)$, so an active row is
recognized by $p_n(y)<8p_{n-1}(y)$.

Store $p_k$ on $Y_k$. For an arbitrary positive odd $y$ let
$v=y\bmod(2\cdot3^k)$. Then $v\in Y_k$ and $H_k(y)=H_k(v)$.
Consequently
\begin{equation}\label{eq:liftprice}
 p_k(y)=p_k(v)+2^{3k}(y-v).
\end{equation}
For the fourth layer the old column gives $p_3(5)=2304$. To
read it at $59$ we must use $2304+2^9\cdot54=29952$.
The old column itself does not repeat.

If $\mathcal B_n(t)$ consists of the active rows in the group
with pair $t$, then
\begin{equation}\label{eq:block}
  \exp \nu_n(t)=\frac{\prod_{y\in \mathcal B_n(t)}8p_{n-1}(y)}
                         {\prod_{y\in \mathcal B_n(t)}p_n(y)}.
\end{equation}
Both empty products equal one. Thus columns of just $3^{n-1}$ and
$3^n$ integers give the two products at any requested coordinate.

\subsection{Parent rows and the last exponent}

Set
\begin{equation}\label{eq:moments}
 J_n=\frac1{3^n}\sum_{y\in Y_n}b_n(y),\qquad
 D_n=\left(\frac1{3^n}\sum_{y\in Y_n}b_n(y)^{3/2}\right)^{2/3}.
\end{equation}
For instance, $J_n=\sum_{x\in\XX_n}2^{-S_n(x)}g_n(x)$.
For $n\ge1$ fix $x\in\XX_{n+1}$ and write
\begin{equation}\label{eq:parent}
 t=U^nx=v+2\cdot3^n j,\quad v\in Y_n,\quad j\ge0,\quad
 a=a(t),\quad y=U^{n+1}x,\quad 2^ay=3t+1 .
\end{equation}
Call $v$ the parent row and $j$ the lift index. The parent is active
by the prefix property and periodicity. Call the child \emph{new}
if $x\notin\XX_n$. The prefix wins at $t$, so $x$ was displayed
at depth $n$ precisely when $t\in Y_n$. Thus the child is new
exactly when $j>0$. For each parent and exponent $a$ there is at most
one child. In fact $2^ay\equiv3v+1\pmod{3^{n+1}}$ determines $y\in
Y_{n+1}$ and hence the winning start. Children with the same $j$
have the same $t$ and therefore the same $a$.

\begin{lemma}[Paired increments]\label{lem:pairs}
For a fixed active parent $v$ at depth $n\ge1$ let
$W_a=2^a b_{n+1}(y)$ for its child with last exponent $a$, using
zero if there is no such child. Then
\[
 W_1=W_2\ge W_3=W_4\ge\cdots\ge0,\qquad
 W_a\le3b_n(v).
\]
\end{lemma}
\begin{proof}
Take an existing child as in \eqref{eq:parent}. Optimality of its
prefix and the option of extending a shorter competitor give
\begin{equation}\label{eq:extend}
 2^a H_{n+1}(y)=3H_n(v)+1,\qquad
 2^a H_n(y)\ge 3H_{n-1}(v)+1 .
\end{equation}
This proves the last bound.

Take $1\le b\le a$, or $b=a+1$ with $b$ even. Let $z$ be the
unique member of $Y_{n+1}$ with
$2^bz\equiv2^ay\pmod{3^{n+1}}$. We claim that
\begin{equation}\label{eq:compare}
 2^b H_k(z)\le2^a H_k(y),\qquad k=n,n+1.
\end{equation}
For a nonempty maximizing path at $z$ let $d$ be its last exponent.
Then $e=d+a-b>0$. In the exceptional case $b=a+1$ this follows
because $2^bz\equiv1\pmod3$ forces every legal $d$ to be even.
Cancelling powers of two gives
\[
 2^e y\equiv 2^d z\pmod{3^{n+1}}.
\]
Consequently $e$ is legal at $y$ and the two predecessors agree
modulo $3^n$. Their tables at depth $k-1$ are equal. Taking the best
prefix there and using $b+e=d+a$ gives \eqref{eq:compare}. The empty
path gives the inequality directly.

At depth $n+1$ we have equality in \eqref{eq:compare} since the
step $b$ at $z$ can use a prefix of intercept $H_n(v)$. Subtract
the inequality at depth $n$ to get
$2^b b_{n+1}(z)\ge W_a>0$. This also shows that the maximizing path
using $b$ has full length and yields a child of $v$. Thus $W_b\ge W_a$.
The two comparisons within each odd-even pair give equality, including
when an entry vanishes.
\end{proof}

\section{New labels and total variation}\label{sec:variation}

There are two ways the table can change. An old label can lose
mass, including by disappearing, and a new label can enter. We need
a summable bound for the second effect. For $n\ge0$ put
\[
 B_{n+1}=\sum_{x\in\XX_{n+1}\setminus\XX_n}\mu_{n+1}(x),
 \qquad
 \mathcal L_n=\sum_{x\in\XX_n}\bigl(\mu_n(x)-\mu_{n+1}(x)\bigr).
\]
Both are nonnegative. We compare $B_{n+1}$ with $J_{n+1}$ at the
\emph{same} depth.

\subsection{Spacing of new children}

\begin{lemma}[Reciprocal sum]\label{lem:sparse}
For any $d$ distinct new children of one parent, let their lift
indices in increasing order be $t_1,\ldots,t_d$. Then
\begin{equation}\label{eq:sparse}
 t_1\ge1\quad(d\ge1),\qquad
 t_k\ge1+2^{k-2}\quad(2\le k\le d),\qquad
 \sum_{k=1}^d\frac1{t_k}\le\frac{227}{100}(1-2^{-d}).
\end{equation}
\end{lemma}
\begin{proof}
For a child of exponent $a$ and lift $j$, \eqref{eq:parent} gives
\[
 v_2\left((3v+1)/2+3^{n+1}j\right)=a-1 .
\]
Among the first $k$ indices the $k$ valuations are distinct, so two
of them are at least $k-2$. Their indices agree modulo $2^{k-2}$.
This gives the spacing bound.

For $d\ge1$ the sum is at most
$1+\sum_{j=0}^{d-2}(1+2^j)^{-1}$. The corresponding infinite sum
is at most
\[
 1+\frac12+\frac13+\frac15+\frac19+\frac18
     <\frac{227}{100}
\]
by summing $2^{-j}$ from $j=4$ on. For $d\ge2$ the omitted tail
is at least $(2/3)\sum_{j\ge d-1}2^{-j}=(8/3)2^{-d}$.
For $d=0,1$ the result follows directly.
\end{proof}

\begin{proposition}[Birth mass]\label{prop:births}
For every $n\ge1$,
\begin{equation}\label{eq:births}
 \frac16 J_{n+1}\le B_{n+1}\le\frac{227}{200}J_{n+1}.
\end{equation}
\end{proposition}
\begin{proof}
Write $d_y=b_{n+1}(y)$, $P=3^{n+1}$. On any active row in $Y_{n+1}$
\begin{equation}\label{eq:logbounds}
 \frac{d_y}{2P}\le\frac{d_y}{y-H_n(y)}
 \le\log R_{n+1}(y)\le\frac{d_y}{y-H_{n+1}(y)}.
\end{equation}
These inequalities follow from $1-1/u\le\log u\le u-1$ and
$y<2P$. For a new child of $v$ with data \eqref{eq:parent},
\[
 2^a(y-H_{n+1}(y))=3(v-H_n(v))+2Pj>2Pj .
\]
Its mass is therefore bounded above by $W_a/(2Pj)$.

For any $u\ge0$ the exponents with $W_a>u$ form an initial segment
$1,\ldots,l$ by Lemma~\ref{lem:pairs}. There are $d\le l$ new
children in this segment. By \eqref{eq:sparse} their reciprocal
indices sum to at most
\[
 \frac{227}{100}(1-2^{-l})
     =\frac{227}{100}\sum_{a=1}^l2^{-a}.
\]
Sum over the intervals between consecutive weight values, multiplying
each inequality by the length of its interval. The resulting inequality
for a parent is
\[
 \sum_{\text{new }a}\frac{W_a}{j_a}
 \le\frac{227}{100}\sum_{a\ge1}2^{-a} W_a
 =\frac{227}{100}\sum_{\text{children }y}d_y .
\]
The sums have finite support. Division by $2P$ and summation over
parents give the upper bound.

At most one child of a parent is old, since it has $j=0$.
If its exponent is one then the child with exponent two is new
and has half its jump $d_y$. If its exponent exceeds one, the
child with exponent one is new and has at least its jump.
Hence at least one third of the sum of the jumps belongs to new
children. The lower bound in \eqref{eq:logbounds} finishes the proof.
\end{proof}

\subsection{A contracting moment}

\begin{lemma}[Moment bounds]\label{lem:moment}
For $n\ge1$ the numbers in \eqref{eq:moments} satisfy
\begin{equation}\label{eq:moment}
  D_n>0,\qquad J_n\le0.874D_n,\qquad D_{n+1}\le0.96455D_n .
\end{equation}
In particular
\begin{equation}\label{eq:pay}
 B_{n+1}+27 D_{n+1}<27 D_n .
\end{equation}
All decimal constants here are exact rationals.
\end{lemma}
\begin{proof}
The fixed row gives strict positivity. Multiples of three have zero
jump, so H\"older's inequality gives $J_n\le(2/3)^{1/3}D_n$.
For each parent $v$ a child with exponent $a$ has
$d_y\le 3\cdot2^{-a} b_n(v)$ by Lemma~\ref{lem:pairs}.
There is at most one child for each $a$. Raising to the power $3/2$
and allowing all positive exponents gives
\[
 D_{n+1}^{3/2}
 \le\frac13\sum_{a\ge1}(3\cdot2^{-a})^{3/2} D_n^{3/2}
 =\frac{\sqrt3}{2\sqrt2-1} D_n^{3/2}.
\]
For clarity,
\[
 \frac23<0.874^3,\qquad
 \frac{\sqrt3}{2\sqrt2-1}<0.947295,\qquad
 0.947295^2<0.96455^3.
\]
The middle bound follows from $\sqrt3<1.732051$ and
$\sqrt2>1.414213$ by squaring. Now \eqref{eq:births} gives
\eqref{eq:pay}, since
\[
    (27+(227/200)\cdot0.874)\cdot0.96455<27.
\]
\end{proof}

\subsection{What the correction controls}

\begin{theorem}[Variation and upper bounds]\label{thm:variation}
With $A_0=0$ and $f$ as in Section~\ref{sec:records},
\begin{align}
 A_{n+1}-A_n&=B_{n+1}-\mathcal L_n,\qquad
 \|\mu_{n+1}-\mu_n\|_1=B_{n+1}+\mathcal L_n,\label{eq:balance}\\
 \sum_{n\ge0}\|\mu_{n+1}-\mu_n\|_1
   &=2\sum_{n\ge1}B_n-\sum_x f(x)<\infty .
 \label{eq:variation}
\end{align}
In particular $\mu_n\to f$ in $\ell^1$ and $A_n\to A_\infty=\sum_x f(x)$.
For $n\ge1$ the missing limiting mass
$e_n=\sum_{x\notin\XX_n} f(x)$ satisfies
\begin{equation}\label{eq:missing}
 e_n\le \sum_{k>n}B_k<27D_n,\qquad
 \|\mu_n-f\|_1=A_n-A_\infty+2e_n .
\end{equation}
For every fixed real $K\ge27$ the bounds
\begin{equation}\label{eq:corrected}
 \UU_n(K)=A_n-\log(4/3)+K D_n
\end{equation}
decrease strictly to $\Delta$. More precisely
\begin{equation}\label{eq:gap}
 \UU_n(K)-\UU_{n+1}(K)>\mathcal L_n+D_n/4000.
\end{equation}
In particular $\Delta<\UU_n(K)$ at every finite positive depth.
\end{theorem}
\begin{proof}
On $\XX_n$ mass is nonincreasing by Proposition~\ref{prop:prefix}.
Splitting the sums gives \eqref{eq:balance}. Summing \eqref{eq:pay}
from $n$ onwards gives the strict tail bound in \eqref{eq:missing}.
Strictness follows by retaining the strict inequality in the first
step and using weak inequalities afterwards. Thus $\sum B_n<\infty$.
Adding the two equalities of \eqref{eq:balance} and telescoping yields
\[
 \sum_{n=0}^{N-1}\|\mu_{n+1}-\mu_n\|_1+A_N
       =2\sum_{k=1}^N B_k .
\]
The variation is summable, so $\mu_n$ is Cauchy in $\ell^1$. The
pointwise limit is already known. This proves convergence and the
identity \eqref{eq:variation}.

Since $\mu_n(x)\ge f(x)$ on $\XX_n$ and is zero off it, splitting
the absolute differences gives the equality in \eqref{eq:missing}.
Every absent label of positive limiting mass enters at a later
level with at least its limiting mass. This proves the remaining
inequality. Finally \eqref{eq:balance} gives
\[
 \UU_n(K)-\UU_{n+1}(K)-\mathcal L_n
    =K(D_n-D_{n+1})-B_{n+1}.
\]
By \eqref{eq:births} and \eqref{eq:moment} this is at least
$[27-(27+(227/200)\cdot0.874)\cdot0.96455]D_n>D_n/4000$.
Use $D_n\to0$ to conclude.
\end{proof}

The correction in \eqref{eq:corrected} accounts for later arrivals.
A large part of the current mass might still be lost. The estimate
gives no stopping time for that loss and makes no monotonicity
assertion about the uncorrected $A_n$.

\section{Ordered sets at a fixed time difference}\label{sec:geometry}

To analyze the row at $U^nx$ we must compare paths from arbitrarily
many starting points. We first bound the energy carried by large
integers on a path without repetitions. This will let us bring a
whole set of comparisons to one finite endpoint.

\subsection{An occupation bound}

\begin{lemma}[Uniform energy tail]\label{lem:tail}
Consider a finite or infinite orbit segment whose inputs to $U$
are distinct. For a segment of $k$ steps these are the vertices
at times $0,\ldots,k-1$ only. Put $T_Y=\sum_{z\ge Y}\ell(z)$,
summing over these inputs. For every integer $Y\ge1$,
\[
     Y T_Y^{25}\le256\cdot25000^{25}.
\]
In particular $T_Y=O(Y^{-0.04})$ uniformly in the segment.
\end{lemma}
\begin{proof}
It suffices to bound finite segments. Let $N(m)$ count their inputs
below $2^m$. Write
\[
 T(z)=
 \begin{cases}z/2 & z\text{ even},\\ (3z+1)/2 & z\text{ odd}\end{cases}
\]
for the shortcut map. The first $m$ input parities determine $z$
modulo $2^m$. Indeed if the first parity agrees, the difference of
the next inputs is the original difference multiplied by $1/2$ or
$3/2$. Induct and use the oddness of $3$.
Weighting a binary word with $u$ ones by $2^u$ gives total weight
$3^m$.

If $z<2^m$ and $S_k(z)\le m$, at least $k$ of the $m$ shortcut
inputs are odd. Thus at most $3^m/2^k$ distinct such $z$ occur.
If $S_k(z)>m$, then
\[
 U^kz=3^k2^{-S_k(z)}z+h_k(z)<3^k+(3/2)^k\le2\cdot3^k.
\]
Unless $z$ is among the last $k$ inputs, its image is again in the
segment. These images are distinct. Consequently
\begin{equation}\label{eq:occupation}
 N(m)\le N(l)+k+3^m/2^k \qquad(2\cdot3^k\le2^l).
\end{equation}

Use $m=8(j+2)$, $l=8(j+1)$, $k=5j+4$ for $j\ge0$.
The size condition follows from $2\cdot3^4\le256$ and $3^5\le256$.
With $R=3^8/2^5=6561/32$ the last term in \eqref{eq:occupation}
is $(3^{16}/16)R^j$. We obtain
\[
 N(8j)\le70R^j .
\]
For the first two indices use $N(8j)\le 2^{8j}$. For the induction
use $5j+4\le5R^j$ and $70R+5+3^{16}/16\le70R^2$.

Each shell $256^j\le z<256^{j+1}$ contributes at most
$70R^{j+1}/(3\cdot256^j)$, since $\ell(z)\le1/(3z)$. Write
$\eta=R/256=6561/8192$. Summation gives
\[
 T_{256^j}\le\frac{70R}{3(1-\eta)}\eta^j\le25000\eta^j .
\]
Take $256^j\le Y<256^{j+1}$ and use $256\eta^{25}<1$.
The bound passes to infinite segments by increasing the length.
\end{proof}

\subsection{One common endpoint}

Return to the base point $x$ of \eqref{eq:phase} and put $y_n=U^nx$.
Let $\Lambda=E_\infty(x)$ in the escaping case and
$\Lambda=+\infty$ in the periodic case.
The energies $E_n(x)$ increase to $\Lambda$, by Lemma~\ref{lem:tail}
in the first case and positivity of the cycle energy in the second.
In an escaping component,
\begin{equation}\label{eq:escape}
 t_i(z)=\Lambda-E_\infty(z)<\Lambda .
\end{equation}
Indeed the two tails from a meeting point agree.

We call an odd integer prime to three a unit. Every positive iterate
of $U$ is a unit. A unit $y$ has a predecessor $z$ by one of the
exponents one and two. Then $4z+1$ is another predecessor. Iteration
gives arbitrarily large predecessors that are units, since whenever
$3\mid z$ we have $3\nmid4z+1$. Given $i\in\Z$, choose
$n>\max(0,i)$ and take $n-i$ successive unit predecessors of $y_n$.
Thus $\TT_i^\times$ is nonempty at every phase.

In a meeting $U^nx=U^kz$ cancel as many common last steps as possible.
The resulting meeting is \emph{first at its time difference}. Either
one length is zero or the two inputs to the last step differ.
Cancellation preserves both the phase and the coordinate.
This is a first meeting with the specified difference of times.

\begin{lemma}[Common endpoint]\label{lem:common}
For any real $B<\Lambda$ there is an $N$ depending only on $x,B$
such that every $t_i(z)\le B$, over all $i\in\Z$, can be written
\[
  U^{N-i}z=y_N,\qquad t_i(z)=E_N(x)-E_{N-i}(z),\qquad i\le N.
\]
In particular, as $i\to+\infty$ the infimum of
$\bigcup_{j\ge i}\TT_j$ tends to $\Lambda$.
\end{lemma}
\begin{proof}
It suffices to bound the base time $n$ in first meetings with
coordinate at most $B$. Once $n\le N$, extending both paths by
$N-n$ steps brings the competing length to $k+N-n=N-i$.

Suppose first that $x$ escapes. In a meeting of two nonrepeating
orbits the time difference is unique. In fact, from two meetings
one can extend the competing path to the later of its two times.
The two corresponding base times must then agree.
Fix a height $M$. For each odd $u<M$ in the component choose a
meeting $U^{a_u}x=U^{b_u}u$. If a first meeting at $n,k$ has
$n>a_u$ and $U^jz=u$ for $j<k$, uniqueness gives
\[
  n-k=a_u-(j+b_u).
\]
The meeting at $a_u,j+b_u$ is earlier at the same time difference,
a contradiction. Hence for all sufficiently large $n$, all $k$
inputs of any such first competing segment are at least $M$.
By Lemma~\ref{lem:tail} their total energy tends uniformly to zero
as $n$ grows. Therefore $E_n(x)-E_k(z)>B$ for all sufficiently
large $n$.

Suppose next that $x$ enters a cycle at time $m$. In a first meeting
with $n>m$, the $k$ competing inputs preceding the meeting are
distinct. Otherwise, for $k>0$ the last of them would lie on the
cycle and would have to be the unique cycle predecessor of $y_n$.
This is $y_{n-1}$, contrary to first meeting. Their energy is thus
uniformly bounded, while $E_n(x)\to\infty$. This proves the same
assertion. Finally no phase above $N$ can contribute a point at
most $B$, and in the escaping case all points lie below $\Lambda$.
\end{proof}

\subsection{One-sided limits}

Write $P_i=\bigcup_{j\ge i}\TT_j$ and
$P_i^\times=\bigcup_{j\ge i}\TT_j^\times$. The sign in
\eqref{eq:phase} reverses the direction from which path energies
can approach a limit.

\begin{lemma}[Deleting initial steps]\label{lem:local}
Fix a length $k$, an odd endpoint $y$ and $c\in\R$.
In some neighborhood of $c$ all energies $d$ of length $k$ histories
of $y$ satisfy $d\ge c$. If such a $d$ is strictly greater than $c$,
then $c$ itself is the energy of a history of $y$ of length strictly
less than $k$ starting at a unit.

Consequently, for fixed $i$ and $t<\Lambda$, in some neighborhood
of $t$ all $u\in P_i$ satisfy $u\le t$, and the occurrence of
$u<t$ there implies $t\in P_{i+1}^\times$.
\end{lemma}
\begin{proof}
Induct on $k$. At length zero the only energy is zero.
For $k>0$ there is nothing to check when $c<0$. When $c=0$ the
existence of a path implies that $y$ is a unit, and the empty path
at $y$ works.

For $c>0$ restrict to $d>c/2$. Some input $z$ satisfies
$\ell(z)>c/(2k)$. Only finitely many $z$ qualify, since
$\ell(z)\to0$ as $z\to\infty$. The last input $v$ is $U^jz$ for
some $0\le j<k$, so there are only finitely many choices for $v$.
For each such $v$ apply the induction hypothesis at endpoint $v$
and energy $c-\ell(v)$. Intersect the resulting neighborhoods
after translating by $\ell(v)$. If a shorter realization is needed,
append the step from $v$ to $y$. Its starting point remains a unit.

For the second assertion choose $t<B<\Lambda$ and restrict to
$u<B$. By Lemma~\ref{lem:common} we can use endpoint $y_N$ throughout.
The competing lengths $k=N-j$ with $j\ge i$ are nonnegative and
at most $N-i$. Apply the first assertion at $E_N(x)-t$ for these
finitely many lengths. A shorter realization increases the phase
by at least one.
\end{proof}

For a set $S$ let $S'$ be its set of
accumulation points, $S^{(0)}=S$, $S^{(d+1)}=(S^{(d)})'$ and
$S^{(\omega)}=\bigcap_{d\ge0}S^{(d)}$.

\begin{proposition}[Order and accumulation]\label{prop:derived}
The sets $\DD_i,\KK_i$ are well ordered and their minima
are attained in $\TT_i,P_i$ respectively. Put
$E=\{E_\infty(x)\}$ in an escaping component and $E=\varnothing$
in a periodic component. For every $i\in\Z$ and integer $d\ge1$,
\begin{equation}\label{eq:derivatives}
 \DD_i^{(d)}=\KK_i^{(d)}
    =\bigcup_{j\ge i+d}\TT_j^\times\ \cup\ E,\qquad
 \DD_i^{(\omega)}=\KK_i^{(\omega)}=E .
\end{equation}
More generally, for any
$\TT_i^\times\subseteq S\subseteq P_i$,
\begin{equation}\label{eq:sandwich}
 S'=P_{i+1}^\times\cup E ,
\end{equation}
and $\KK_i\cap(-\infty,c_i]$ is finite.
\end{proposition}
\begin{proof}
First $P_i$ is bounded below. Apply Lemma~\ref{lem:common} with
$B=0$. Points at most zero use competing lengths at most
$\max(0,N-i)$ and each input costs at most $\ell(1)$.
A strictly decreasing sequence in $P_i$ would tend to a finite
limit $t<\Lambda$ from above, contrary to Lemma~\ref{lem:local}.
Thus $P_i$ is well ordered. That lemma also gives
$P_i'\subseteq P_{i+1}^\times\cup E$ since the only possible finite
limit outside $(-\infty,\Lambda)$ is $\Lambda$ in the escaping case.
Consequently $\KK_i\subseteq P_i\cup E$, which is still well ordered.
The two nonempty sets $\TT_i,P_i$ have minima, and taking closures
preserves their minima.

For the opposite inclusion in \eqref{eq:sandwich}, take a unit
source $z$ at phase $i+1$ with coordinate $t$. Each unit predecessor
$v$ of $z$ gives $t-\ell(v)\in\TT_i^\times$. These approach $t$
strictly from below as $v\to\infty$. Thus
$\TT_{i+1}^\times\subseteq(\TT_i^\times)'$. The latter set is closed,
so applying the same argument successively puts all of
$P_{i+1}^\times$ in it. In the escaping case, take unit points at
phases tending to $+\infty$. They converge to $\Lambda$ by
Lemma~\ref{lem:common}. This proves \eqref{eq:sandwich}.

In $\R$ we have $(\overline S)'=S'$ and
$\overline S=S\cup S'$. In particular
$\overline{\TT_i^\times}=P_i^\times\cup E$. Hence the first
derivative of either closed set in \eqref{eq:closed} is
$\overline{\TT_{i+1}^\times}$. Iteration proves the finite-order
formula in \eqref{eq:derivatives}. No $t<\Lambda$ survives all
finite orders, by Lemma~\ref{lem:common}, and every member of $E$
does survive.

Finally an infinite subset of $\KK_i\cap(-\infty,c_i]$ would
have an accumulation point in $[q_i,c_i]$. By the equality of
first derivatives this would be an accumulation point of $\TT_i$.
Such points are strictly larger than $c_i$, since a point below
$\Lambda$ can only be approached from below. This proves finiteness.
\end{proof}

Only finitely many points of $\KK_i$ can lie below the minimum
$c_i$ of $\DD_i$. The derived sets do not tell us whether a shorter
history ties or improves on $c_i$. That comparison determines
whether the phase contributes a positive mass.

\section{Stabilization and component recovery}\label{sec:minima}

\subsection{Reading a minimum at a late endpoint}

\begin{proposition}[Exact stabilization]\label{prop:stable}
Fix $x$ and $i$. For all sufficiently large $n$ put $k=n-i$.
Then $k\ge1$ and
\begin{align}
 E_n(x)-V_k(y_n)&=q_i,\label{eq:floor}\\
 V_k(y_n)-V_{k-1}(y_n)&=q_{i+1}-q_i=w_i .\label{eq:share}
\end{align}
Also $q_i=\min(c_i,q_{i+1})$. At phase $i$ there is a permanent
winner if and only if $w_i>0$. When it exists it is unique, equals
$\oddpart(3^i x e^{c_i})$ and has limiting mass $w_i$.
For every fixed odd start $z$, both $f_n(z)$ and $\mu_n(z)$ are
eventually equal to $f(z)$, which is positive precisely when $z$ is
a permanent winner.
\end{proposition}
\begin{proof}
Each path of length $l\le k$ ending at $y_n$ has phase $n-l\ge i$.
Its energy subtracted from $E_n(x)$ therefore gives a point of $P_i$.
Taking the maximum path energy minimizes this difference, so the
left side of \eqref{eq:floor} is at least $q_i$.
Take a source attaining $q_i$ at some phase $j\ge i$. After extending
the meeting to time $n$ it gives a path of length $n-j\le k$ for all
large $n$. This proves equality. Apply it again at $i+1$ and subtract
to obtain \eqref{eq:share}. The recursion for $q_i$ follows from
$P_i=\TT_i\cup P_{i+1}$.

Suppose $w_i>0$. The minimum $q_i$ must equal $c_i$ and be attained
by a source at phase $i$. From some time onwards this source
attains $V_k(y_n)$ and the increase in \eqref{eq:share} is positive.
It wins at all earlier lengths as well, by the prefix property.
Equation~\eqref{eq:phase} recovers it by taking the odd part.

Conversely a permanent winner at phase $i$ has increasing table
value at each of these late comparisons. Hence $w_i>0$ and its
coordinate equals $q_i=c_i$. This also proves uniqueness. Its
scores $f_k$ are eventually equal to $w_i$ since $k=n-i$ runs
through all sufficiently large integers. Apply this argument with
base $z$ and phase zero to any permanent $z$. The remaining starts
eventually lose and have score zero from then on. Finally use
Proposition~\ref{prop:prefix} to pass to $\mu_n$.
\end{proof}

The comparison is strict even in the limit for every permanent
winner. Monotonicity of its scores alone would allow them to tend
to zero. The exact equality in \eqref{eq:share} excludes this
possibility.

\subsection{Adding the shares}

\begin{proposition}[One component]\label{prop:sum}
Write $\Gamma(x)$ for the component of $x$. If it has cycle $C$,
then $w_{i+r_C}=w_i$ and for every $a\in\Z$,
\[
   \sum_{z\in\Gamma(x)}f(z)=\sum_{i=a}^{a+r_C-1}w_i=L_C>0 .
\]
If $\Gamma(x)=D$ escapes, then
\[
   \sum_{z\in D} f(z)=\sum_{i\in\Z}w_i=F_D>0 .
\]
In particular each component contains a permanent winner.
\end{proposition}
\begin{proof}
A source in $\Gamma(x)$ has at least one phase. If it has two,
extend both meetings until the two times on the source path
agree. The difference of the corresponding base times equals
the phase difference.

In the periodic case we may extend both meetings past entry to
the cycle. Their phase difference is then divisible by $r=r_C$.
Conversely a phase can be shifted by $r$ in either direction by
changing the base time on the cycle, after extending far enough.
Each source therefore occurs at exactly one phase in a given
interval of $r$ consecutive integers. The energy in one turn is
$L_C$ by \eqref{eq:energy}, since the start and end agree.
Use \eqref{eq:floor} at $n,i$ and $n+r,i+r$. The endpoint and the
competing length are unchanged, so
\[
 q_{i+r}=q_i+L_C .
\]
This makes the shares periodic and gives their sum by telescoping.
Proposition~\ref{prop:stable} identifies each positive share with
one atom and counts every atom once.

In the escaping case the phase is unique. The same identification
gives the first equality, with a summable family by
Theorem~\ref{thm:variation}. By \eqref{eq:escape} each $q_i$ is
$\Lambda-E_\infty(z)$ for some $z\in D$. Also $q_j\to\Lambda$ as
$j\to+\infty$, by Lemma~\ref{lem:common}. Thus
\[
 \sum_{i\in\Z} w_i
   =\sup_{a<b}(q_b-q_a)
   =\sup_{a\in\Z}(\Lambda-q_a)
   =\sup_{z\in D} E_\infty(z).
\]
For the first equality, each finite set of indices is contained in
an interval and the shares are nonnegative. For the last equality,
the reverse bound follows by taking for $a$ the phase of any given
$z$, so that $q_a\le\Lambda-E_\infty(z)$. Each orbit energy is
positive. This also proves the assertion about permanent winners.
\end{proof}

Propositions~\ref{prop:derived}, \ref{prop:stable} and~\ref{prop:sum}
prove Theorem~\ref{thm:phase}. In particular the supremum in the
escaping case arises by extending the interval of phases to the
left. The proof requires no start realizing that supremum.

\subsection{Which orbits realize the energy?}

Fix a base $x$ in an escaping component $D$. Each start $z\in D$
has a unique phase, denoted by $i(z)$. Write $\Lambda=E_\infty(x)$.

\begin{proposition}[Maxima on phase tails]\label{prop:tails}
For every $i\in\Z$ there is a least $j\ge i$ with $w_j>0$.
If $z_j$ is its permanent winner, then
\begin{equation}\label{eq:tails}
  \sum_{k\ge i}w_k=\Lambda-q_i
    =E_\infty(z_j)=\max_{\substack{z\in D\\ i(z)\ge i}}E_\infty(z).
\end{equation}
The energies $E_\infty(z_j)$ strictly decrease as $j$ runs through
the phases with positive share. In particular $D$ has infinitely
many permanent winners and
\[
 F_D=\sup_{p\ {\rm permanent\ in}\ D}E_\infty(p).
\]
Some start in $D$ realizes $F_D$ if and only if
$\{i\in\Z:w_i>0\}$ has a least member. In that case the winner at
that phase realizes $F_D$.
\end{proposition}
\begin{proof}
By attainment and \eqref{eq:escape} we have $q_i<\Lambda$.
Since $q_k\to\Lambda$ as $k\to+\infty$, there is a first $j\ge i$
with $q_{j+1}>q_j$. Then $q_i=q_j=t_j(z_j)$. Telescoping and
\eqref{eq:escape} give the first two equalities in \eqref{eq:tails}.
For $i(z)\ge i$ we have $\Lambda-E_\infty(z)=t_{i(z)}(z)\ge q_i$,
proving the maximum assertion.

For $a<b$ with $w_a,w_b>0$, we have $q_a<q_{a+1}\le q_b$.
Their winners are distinct and the earlier one has greater orbit
energy. Phases with positive share are unbounded above, giving infinitely many
winners. Take $i=i(z)$ in \eqref{eq:tails}. The energy of the orbit from
$z$ is bounded by that of a permanent winner. This proves the supremum
formula. If a start attains the supremum, so does a winner, and no
earlier phase can have positive share. Conversely the earliest winner,
if it exists, dominates all other winners.
\end{proof}

The maximum in \eqref{eq:tails} concerns the \emph{whole forward
orbit} of $z_j$. Its individual atom is only the difference between
this energy and the energy of the next winner.

\subsection{The share in the component of one}

For clarity write $w_i(x)$ when varying the base. At \emph{any}
fixed phase $i$ we have the dichotomy
\begin{equation}\label{eq:phasegap}
 \begin{aligned}
   U^m x=1\ \text{for some }m&\quad\Longrightarrow\quad
       w_i(x)=\log(4/3),\\
   U^m x\ne1\ \text{for all }m&\quad\Longrightarrow\quad
       w_i(x)\le\log(10/9).
 \end{aligned}
\end{equation}
The component of one has period one, so a single share gives its
entire energy by Proposition~\ref{prop:sum}. In every other
component a positive share equals $f(z)$ for some $z\ge3$, and
$f(z)\le\ell(z)\le\ell(3)$ by \eqref{eq:margin}. This proves
\eqref{eq:phasegap}, including the case of a zero share. Hence for
any chosen $i$ the assertion $w_i(x)>\log(10/9)$ for every odd
$x$ is equivalent to the Collatz conjecture. Formula~\eqref{eq:share}
does not give a uniform depth at which to read these limiting values.

\subsection{From visible paths to the limiting array}

The pair $\tau(x)$ of $\Gamma(x)$ is now well defined by
Proposition~\ref{prop:sum}. Different components have different
names. Recall that the observed pair $\tau_n$ in
Section~\ref{sec:reading} uses only paths with active labels.

\begin{proposition}[Finite grouping]\label{prop:groups}
Every observed group lies in a single component. A nonzero visible
return length in the second coordinate is the least period of that
component. For each permanent $x$, eventually $x\in\XX_n$ and
$\tau_n(x)=\tau(x)$. At every $n\ge1$ the group of one is the
singleton $\{1\}$ with pair $(1,1)$. Every other visible label in
its true component has second coordinate zero.
\end{proposition}
\begin{proof}
Path intersection implies membership in the same component.
Transitivity follows by extending meetings to a common time on
the intermediate orbit. If any vertex repeats on one path, the
first occurrence in the repetition is already on a cycle. The
least return is visible within the same time interval, and no
other path in the group can show a shorter positive return.

Take a permanent $x$ and let $z$ be the least permanent winner
of its component. Both are eventually displayed. A fixed meeting
of $x,z$ then lies on the displayed paths for all sufficiently
large $n$. The finitely many smaller possible names in that
component are nonpermanent and eventually disappear. Thus the
observed name becomes $z$. In a periodic component the path from
$x$ eventually displays a full turn. In an escaping component a
return is impossible.

An active path reaching one would end there and so has label one,
by uniqueness on that row. No other active path meets it. In its
basin every repetition takes place at one. Hence all other groups
from this basin are unresolved for as long as they are visible.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:recovery}]
Variation and stabilization were proved in
Theorem~\ref{thm:variation} and Proposition~\ref{prop:stable}.
By Proposition~\ref{prop:sum} the array $\nu$ is obtained by
assigning each limiting mass $f(x)$ to $\tau(x)$. Its sum is
$A_\infty$ and the fixed component contributes precisely $\log(4/3)$.
This gives the scalar identity in \eqref{eq:mainlimit}.

For the array error, a displayed label assigned to its true pair
contributes at least $f(x)$ at that pair in \emph{both} arrays,
since $\mu_n(x)\ge f(x)$ on $\XX_n$. Sum first within each pair
and then over pairs. With $e_n$ from \eqref{eq:missing} this gives
\[
  \sum_t\min(\nu_n(t),\nu(t))
     \ge\sum_{\substack{x\in\XX_n\\\tau_n(x)=\tau(x)}}f(x)
     =A_\infty-e_n-\eps_n .
\]
The arrays are nonnegative, so
\[
 \|\nu_n-\nu\|_1=A_n+A_\infty-2\sum_t\min(\nu_n(t),\nu(t))
     \le A_n-A_\infty+2e_n+2\eps_n .
\]
Apply \eqref{eq:missing} to get \eqref{eq:misplaced}. For each
fixed $x$ the summand of $\eps_n$, extended by zero off $\XX_n$,
eventually vanishes. Indeed, if $f(x)>0$, the observed pair
eventually agrees with $\tau(x)$ by Proposition~\ref{prop:groups}.
Dominated convergence with the summable bound $f$ gives $\eps_n\to0$.
This proves the array limit.

It remains to check presence at a fixed pair $t=(z,r)\in\N^2$.
If $z\notin\OO$, both arrays vanish there. For $z\in\OO$, the pair
occurs at depth $n$ exactly when $z\in\XX_n$ and
$\tau_n(z)=t$. Indeed the least label of a group belongs to
that group. Similarly $\nu(t)>0$ exactly when $z$ is permanent
and $\tau(z)=t$. A nonpermanent $z$ eventually disappears.
For a permanent $z$ apply Proposition~\ref{prop:groups}. This proves
the assertion about the support, including coordinates of limiting
mass zero.
\end{proof}

To implement the grouping rule, start with the singleton containing
a given label and at each round add all neighboring labels. Each
round before stabilization adds at least one label. Thus
$|\XX_n|$ rounds suffice. The returns can be found by comparing
pairs of times on each path of the resulting group. Together with
\eqref{eq:block} and the decoding in Section~\ref{sec:prices}
this computes $\exp\nu_n(t)$ by integer operations, as a pair of
positive integers. In particular no orbit information beyond the
displayed paths is used.

\section{Separating cycles and escape}\label{sec:types}

\subsection{A rational cutoff}

There is a second way to separate the contributions in
\eqref{eq:mainlimit}. It uses a comparison at each endpoint and
does not require grouping. Define
\begin{equation}\label{eq:cutoff}
 Q_n=\prod_{j=0}^{n-1}\left(1+\frac1{3(2j+1)}\right),\qquad
 I_n(y)=\one_{\{Q_n p_n(y)<2^{3n}y\}}.
\end{equation}
The comparison can be made with integers by clearing the factors
$3(2j+1)$. Let
\[
 A_n^{\rm per}=\sum_{\substack{y\in Y_n\\ y>1}} I_n(y)\log R_n(y),
 \qquad
 A_n^{\rm rem}=\sum_{\substack{y\in Y_n\\ y>1}} (1-I_n(y))\log R_n(y).
\]
The \emph{extra-cycle test} succeeds at depth $n$ if some
$y\in Y_n$ with $y>1$ satisfies both $R_n(y)>1$ and $I_n(y)=1$.
For example $I_1(1)=0$ by equality in the comparison and $I_2(1)=1$.
The row at one is excluded at both depths.

\begin{theorem}[Two contributions]\label{thm:separate}
For any odd endpoint, $I_n(y)=1$ implies that $y$ lies on a cycle.
For each fixed $x\in\OO$, eventually $I_n(U^nx)$ is one if the
orbit is eventually periodic and zero otherwise. Moreover
\begin{equation}\label{eq:separate}
 A_n^{\rm per}\longrightarrow\sum_{C\ne\{1\}} L_C,\qquad
 A_n^{\rm rem}\longrightarrow\sum_{D\ {\rm escaping}} F_D.
\end{equation}
An extra cycle exists if and only if the extra-cycle test succeeds
at some depth.
In that event it succeeds at all sufficiently large depths.
\end{theorem}
\begin{proof}
The strict comparison is equivalent to $V_n(y)>\log Q_n$.
On a path of $k\le n$ steps with distinct inputs, the $j$th smallest
input, starting at $j=0$, is at least $2j+1$. Its energy is at most
$\log Q_k\le\log Q_n$. Thus whenever the comparison holds, a maximizing
path has a repeated input and ends on a cycle.

Once $x$ enters a cycle $C$, each energy increment is at least
$\min_{y\in C}\ell(y)>0$, while $\log Q_{n+1}-\log Q_n=\ell(2n+1)\to0$.
Thus $E_n(x)-\log Q_n\to+\infty$ and eventually
$V_n(U^nx)\ge E_n(x)>\log Q_n$. On escaping orbits the comparison
always fails, by the preceding paragraph.

Reindex the two sums by their active starts. Every fixed label with
positive limiting mass is permanent. Its endpoint equals one only
when the label is one. Thus the limiting partition on these labels
is the desired one. Replacing $\mu_n$ by $f$ in either restricted
sum changes it by at most $\|\mu_n-f\|_1$. Extend the indicators
by zero off $\XX_n$ and apply dominated convergence with bound $f$.
Proposition~\ref{prop:sum} now gives \eqref{eq:separate}.
If there is an extra cycle, its component has a permanent winner
whose endpoint eventually passes the test on an active row other
than one. The converse follows from soundness of the comparison.
\end{proof}

\subsection{Exact recovery on a given cycle}

A single successful comparison certifies a periodic endpoint.
If a cycle is known, we can ask a different question. At what
point can we read off all the permanent winners in its component?
The next test uses only rows ending on that cycle. We impose no
condition on where the winning starts lie.

\begin{theorem}[Rotation of the cycle rows]\label{thm:rotation}
Let $C$ be a cycle of $U$. At every $n\ge1$,
\begin{equation}\label{eq:turnbound}
 \prod_{y\in C}R_n(y)\ \ge\ e^{L_C}=\frac{2^{s_C}}{3^{r_C}} .
\end{equation}
There exists a depth $N\ge1$ at which
\begin{equation}\label{eq:ready}
       y\le 2N+1\quad\text{and}\quad I_N(y)=1
                  \qquad\text{for every }y\in C .
\end{equation}
For any such $N$ and every $n\ge N$, equality holds in
\eqref{eq:turnbound} and
\begin{equation}\label{eq:rotation}
 V_n(Uy)=V_{n-1}(y)+\ell(y),\qquad R_{n+1}(Uy)=R_n(y)
                       \quad(y\in C).
\end{equation}
The winning starts of the active rows in $C$ at depth $n$ are
precisely the permanent winners of the component. On each such row
the start $z$ remains the winner at the next endpoint and
$f(z)=\log R_n(y)$, where $y=U^nz$.

Consequently a component has finitely many permanent winners if
and only if it is periodic. In that case it has at most $r_C$.
\end{theorem}
\begin{proof}
Extending a best path at $y$ gives
$V_n(Uy)\ge V_{n-1}(y)+\ell(y)$. Since $U$ permutes $C$,
\begin{equation}\label{eq:turnexcess}
 \sum_{y\in C}\log R_n(y)-L_C
   =\sum_{y\in C}\bigl(V_n(Uy)-V_{n-1}(y)-\ell(y)\bigr)\ge0 .
\end{equation}
This proves \eqref{eq:turnbound}, even at depths at which some
vertices of $C$ are outside $Y_n$. Use \eqref{eq:liftprice} for those
vertices.

By Theorem~\ref{thm:separate}, $I_n(U^ny)=1$ eventually for each
$y\in C$. There are only finitely many such $y$, and $U^n$ permutes
them. This proves existence in \eqref{eq:ready}. Both conditions persist.
The size bound weakens with $n$. For $y\in C$ it gives
$\ell(y)\ge\ell(2n+1)$, so
\[
 V_{n+1}(Uy)\ge V_n(y)+\ell(y)
   >\log Q_n+\ell(2n+1)=\log Q_{n+1}.
\]

Now fix $n\ge N$ and $y\in C$. Every maximizing path at $Uy$
of length at most $n$ has a repeated input, by the strict cutoff.
Its last input is therefore on $C$ and must be $y$, the unique
cycle predecessor of $Uy$. Removing that step gives the opposite
inequality in $V_n(Uy)\ge V_{n-1}(y)+\ell(y)$. This proves the
first identity in \eqref{eq:rotation} and equality in
\eqref{eq:turnexcess}. Subtract the identity at depth $n$ from
the one at depth $n+1$ to get the second identity.

If a row at $y$ is active, the path extended from its winner now
attains the next maximum at $Uy$ with the same positive increment.
Iteration and the prefix property make the winner permanent,
with exactly this limiting mass. Conversely, every permanent
winner in the component eventually has its endpoint in $C$.
Follow its winning path backwards from any such depth greater
than $n$. At each step down to depth $n$ the preceding input must
be the cycle predecessor, as just proved. Hence its endpoint at
depth $n$ was already in $C$. Finally $2n+1<2\cdot3^n$ for
$n\ge1$, so all these rows are displayed. Each of the $r_C$ rows
has at most one winner. Proposition~\ref{prop:tails}
gives infinitely many permanent winners in every escaping component.
\end{proof}

For $C=\{1\}$ equality in \eqref{eq:turnbound} holds from the start,
whereas \eqref{eq:ready} first holds at depth two.
To apply the test to a supplied cycle, compute successive prices
at its $r_C$ vertices by Section~\ref{sec:algorithm}. Test
\eqref{eq:ready} on \emph{all} of them, including inactive rows.
When it holds, apply \eqref{eq:decode} to the active rows alone.
This procedure does not require finding other cycles. It certifies
the limiting masses of these winners. Other active paths in the
same component may still contribute to the finite table.

\subsection{Consequences for the conjecture}

\begin{corollary}[Criteria from the sums]\label{cor:sums}
The Collatz conjecture is equivalent to each of the following.
\begin{enumerate}
\item The only permanent winner is one.
\item $\Delta=0$.
\item $\displaystyle\lim_{n\to\infty}\prod_{y\in Y_n} R_n(y)=4/3$.
\item For fixed $K\ge27$, $\inf_{n\ge1}\UU_n(K)=0$, or equivalently,
for every $\eps>0$ there is $n\ge1$ with $\UU_n(K)<\eps$.
\item The extra-cycle test of Theorem~\ref{thm:separate} never succeeds
and $A_n^{\rm rem}\to0$.
\end{enumerate}
\end{corollary}
\begin{proof}
Removing the initial even steps and grouping the steps from odd
input to odd input gives the equivalence of the ordinary map,
the shortcut map $T$ and $U$ for reaching one. Since $U1=1$, this
is the assertion that there is only one component. Apply
Propositions~\ref{prop:stable} and~\ref{prop:sum}, noting that a
permanent winner reaching one must be one. Each additional component
would contribute strictly positively in \eqref{eq:mainlimit}.
The product equals $\exp A_n$. The last two equivalences follow from
Theorems~\ref{thm:variation} and~\ref{thm:separate}.
\end{proof}

A successful extra-cycle test certifies a cycle other than $\{1\}$.
An unresolved group or a positive remainder at a finite depth does
not certify escape. In fact $A_n^{\rm rem}$ includes any contribution
from a periodic endpoint that has yet to pass the comparison.

\section{The two extrema and a shorter witness}\label{sec:witness}

\subsection{Removing the restriction to representatives}

\begin{lemma}[All odd starts]\label{lem:all}
For every $n\ge1$ both extrema exist and
\begin{equation}\label{eq:all}
 m_n=\min\{x\in\OO:x>1,\ f_n(x)>0\},\qquad
 \log M_n=\max_{x\in\OO,\ x>1}f_n(x).
\end{equation}
\end{lemma}
\begin{proof}
Start at $u=2^{n+1}-1$. The first $n$ gaps are one, as follows
from $U^ju+1=2^{n+1-j}3^j$ for $0\le j\le n$. The path attains
the largest possible intercept $(3/2)^n-1$ and so sets a record.
It ends at $2\cdot3^n-1$. Its suffix of length $n-1$ also attains
the corresponding largest intercept at depth $n-1$, giving
$f_n(u)=\ell(u)>0$.
The only label ending at one is one. Thus the displayed nontrivial
labels suffice for both a minimum and a positive maximum.

Every actual winner omitted from the display has
$x\ge2^{S_n(x)+1}\ge2^{n+1}>u$ by \eqref{eq:display}. Its score
is at most $\ell(x)<\ell(u)$, so neither extremum changes on adding
these starts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extrema}]
The sets in the minimum decrease by the prefix property and all
the scores in the maximum are nonincreasing. Also
$0<\log M_n\le\ell(m_n)$ by \eqref{eq:margin}.
If the conjecture holds, every fixed finite set of nontrivial
starts eventually loses, by Corollary~\ref{cor:sums}. Hence
$m_n\to\infty$ and $M_n\to1$. Each extremum must change strictly
infinitely often.

If the conjecture fails, take a nontrivial permanent winner $z$.
Then $m_n\le z$ for all $n$, so this integer sequence stabilizes.
Also $\log M_n\ge f(z)>0$. Only finitely many $x$ satisfy
$\ell(x)\ge f(z)$, and each of their scores stabilizes by
Proposition~\ref{prop:stable}. Their maximum stabilizes as well.
The equivalence using $\Delta$ is Corollary~\ref{cor:sums}.
\end{proof}

\subsection{Two consecutive changes}\label{sec:four}

\begin{example}[Different times of change]\label{ex:four}
The two changes around the layer in Section~\ref{sec:reading} are
\[
\begin{array}{c|ccc}
 n&3&4&5\\ \hline
 m_n&7&7&9\\
 M_n&22/21&28/27&28/27 .
\end{array}
\]
\end{example}
\begin{proof}
The fixed path gives $p_k(1)=6^k$. For the other two endpoints
the recursion \eqref{eq:bellman}, or the integer recursion of
Section~\ref{sec:algorithm}, gives
\[
 \begin{array}{c|rrrr}
 y&p_2&p_3&p_4&p_5\\ \hline
 5& &2304&18144&139968\\
 13&792&6048&46656&
 \end{array}
\]
Read $8p_{k-1}/p_k$ and the odd part of $p_k/3^k$ on an active row.
The paths from $7,9$ are those displayed above. The smaller possible
starts $3,5$ have reached one by time three. Thus $m_3=m_4=7$.
At depth three the factor at $13$ attains the upper bound $22/21$.
At depth four the factor at $5$ is $64/63$. All starts at least
$9$ have factor at most $28/27$, attained at $13$ by $9$. These
two paths meet, and their group has least label $7$ and no return
by Proposition~\ref{prop:groups}. At depth five the path from $7$
ends at one, while the path from $9$ wins at $5$ with factor
$28/27$. This gives both extrema at depth five.
\end{proof}

\subsection{One endpoint at the next depth}

For $n\ge1$ put
\[
 d_n(x)=E_n(x)-V_{n-1}(U^nx),\qquad
 \AAc=\{x\in\OO:x>1,\ Ux\ne1\}.
\]
The signed difference $d_n(x)$ compares only with shorter paths.
It may be positive even when a path of equal length wins instead,
as in \cite[Example~2.5]{records}. There $1366009$ sets a record
at every depth from one to eleven. At depth twelve it beats every
shorter history at endpoint $692327$, but $170751$ wins at that
depth. The restriction to $\AAc$ removes
direct preimages of one, for which $d_n(x)=\ell(x)>0$ at every
depth. A \emph{shorter witness} against $(x,n)$ is a pair $(z,k)$
such that
\begin{equation}\label{eq:witness}
 z\in\OO,\qquad 0\le k<n,\qquad U^kz=U^nx,\qquad E_k(z)\ge E_n(x).
\end{equation}
A tie suffices. For instance $U^3(23)=U^2(69)=5$ and
$S_3(23)=S_2(69)=7$. Since $69=3\cdot23$, the two histories have
equal energy. This gives a witness without any minimality claim.

\begin{proposition}[Shorter comparisons]\label{prop:short}
For $n\ge1$,
\[
 m_n=\min\{x\in\AAc:d_n(x)>0\},\qquad
 \log M_n=\max_{x\in\AAc}d_n(x).
\]
A strict rise $m_{n+1}>m_n$ occurs exactly when there is a shorter
witness against $(m_n,n+1)$. The Collatz conjecture is equivalent
to the existence of such a witness against $(m_n,n+1)$ for
arbitrarily large $n$.
It is also equivalent to the statement that for every $x\in\AAc$
there exists $n\ge1$ with a shorter witness against $(x,n)$.
\end{proposition}
\begin{proof}
Every nontrivial winner lies in $\AAc$. Suppose $x\in\AAc$ and
$d_n(x)>0$. Then $y=U^nx\ne1$. Indeed, otherwise $n\ge2$ and
the first two inputs are at least three. Since
$2\ell(3)<\ell(1)$ we get
\[
 E_n(x)\le2\ell(3)+(n-2)\ell(1)<(n-1)\ell(1)=V_{n-1}(1).
\]
At $y$ the optimum is attained at length $n$, say from $z>1$.
Deleting its first step gives
\[
 E_n(z)\ge E_n(x)>V_{n-1}(y)\ge E_n(z)-\ell(z).
\]
Write $s=S_n(x)$ and $t=S_n(z)$. Exponentiating at the common
endpoint gives
\begin{equation}\label{eq:dominate}
      0\le 2^{t-s}x-z<1/3 .
\end{equation}
If $t\ge s$ this difference is an integer and oddness forces $z=x$.
Otherwise $2z<x$ by oddness, and uniqueness of the maximizing path
gives $d_n(z)>d_n(x)$. Thus any positive comparison that fails to
win is strictly dominated in both extrema by an actual record.
Apply Lemma~\ref{lem:all}.

A shorter witness exists exactly when $d_n(x)\le0$, by attainment.
Since $m_n\in\AAc$ and $m_{n+1}\ge m_n$, the minimum formula gives
\[
 m_{n+1}=m_n\quad\Longleftrightarrow\quad d_{n+1}(m_n)>0.
\]
Negating both sides gives the stated single-endpoint test, including
a tie with a shorter history. Theorem~\ref{thm:extrema} now proves
the first equivalence. For the second, if the conjecture holds, take
$n$ with $m_n>x$. Conversely a nontrivial permanent winner could
never have such a witness.
\end{proof}

\begin{lemma}[A shortest witness]\label{lem:shortest}
If a shorter witness against $(x,n)$ exists, choose one $(z,k)$
of least length. Put $j=n-k$ and $e=S_n(x)-S_k(z)$. Then $k>0$,
\begin{equation}\label{eq:strip}
     0\le 3^j 2^{-e}x-z<1/3,\qquad
     e=0\ \text{or}\ e\ge2,\qquad
     z=\left\lfloor3^jx/2^e\right\rfloor .
\end{equation}
\end{lemma}
\begin{proof}
Since $E_n(x)>0$, the empty path cannot witness. At the common
endpoint the last inequality of \eqref{eq:witness} amounts to
$G_k(z)z\le G_n(x)x$. Dropping the first step changes the left
side to $G_k(z)(z+1/3)$. By minimality this exceeds the right side.
Division gives the first part of \eqref{eq:strip}. For $e<0$ the
difference would be an even integer minus an odd one, and for
$e=1$ it would be a half-integer. Both are impossible. The floor
formula follows.
\end{proof}

Thus each proposed pair of division counts at fixed lengths leaves
at most one start to check for a shortest witness. The proposed
counts and the actual endpoint must still be verified. For example,
take $x=31$, $n=4$, $k=1$ and $z=209$. The counts are $4$ and $2$,
so $j=3$, $e=2$ and $3^3\cdot31/4-209=1/4$ satisfies the strip
in \eqref{eq:strip}. Yet $U^4(31)=161$ and $U(209)=157$.
Indeed $31=2^5-1$ sets a record at depth four.
We next avoid searching over witness lengths and division counts
simultaneously.

\section{Integer calculation of one row}\label{sec:algorithm}

At a fixed endpoint $y\in\OO$, maximizing the intercept is equivalent
to minimizing the positive residual $y-h_k(x)=G_k(x)x$. The scaling
in \eqref{eq:scaled} permits the entire calculation with integers.

For an explicit cost bound, charge one operation for each addition,
nonnegative subtraction, multiplication, quotient, parity test, left
shift, minimum or choice between two values based on an equality.
Loops are unrolled. Copying and bookkeeping for the cost itself
are free. Write $\mathrm{bits}(y)=1+\lfloor\log_2 y\rfloor$.
During a trial we allow $T(0)=0$. A zero candidate fails the
oddness test.

\begin{theorem}[Single-row algorithm]\label{thm:row}
For any $N\ge1$ and $y\in\OO$ the following recursion computes
the positive integers $p_0(y),\ldots,p_N(y)$ and determines the
winning path at every strict increase of $H$ at $y$. It uses
$N(N+1)$ candidate pairs $(n,s)$ and at most $3N^2(N+1)$ shortcut steps.
One implementation computes the prices in exactly
\begin{equation}\label{eq:count}
  (20N^3+55N^2+41N)/2\le58N^3
\end{equation}
operations, with at most $6N+2+\mathrm{bits}(y)$ bits in each
primitive result.
\end{theorem}

\noindent
Start with $p_0=y$. At stage $k=0,\ldots,N-1$ put $r=p_k$ and
$n=k+1$. For each $s=n,\ldots,3n-1$ form
\begin{align}
 z_s&=\left\lfloor\frac{2^s r}{3^n2^{3k}}\right\rfloor,
 \label{eq:guess}\\
 b(s)&=\begin{cases}
 3^n z_s2^{3n-s},
      &z_s\text{ odd},\ T^s z_s=y,\
        \#\{0\le j<s:T^j z_s\text{ odd}\}=n,\\
 8r, &\text{otherwise}.
 \end{cases}\label{eq:bid}
\end{align}
Set $p_n=\min(\{8r\}\cup\{b(s):n\le s<3n\})$.

\begin{proof}
Suppose $r$ has its stated value. The option $8r$ carries forward
the best previous residual in the new scale. The three tests in
\eqref{eq:bid} identify an actual $n$-step odd path of division
count $s$. Indeed, between successive odd shortcut inputs the time
is precisely $a$ at the first of them, and the final vertex $y$ is
odd. The count includes the initial vertex and excludes the final
one. Hence every accepted value is the scaled residual of an
admissible path. If there is a strict improvement, its true count
is tested and \eqref{eq:clock} makes \eqref{eq:guess} return its
true start. Induction proves that the recursion returns \eqref{eq:scaled}.

On a strict improvement recover $x$ and $s$ by \eqref{eq:decode}.
The winning path is then obtained by iteration from $x$.

There are $2n$ trials at stage $n$, each using fewer than $3n$
shortcut steps. This gives the first two counts. To check
\eqref{eq:count}, form $n=k+1$, $2n$ and the initial minimum $8r$
in three operations. Index the trials by $a=0,\ldots,2n-1$.
The following implementation uses the same number of operations
for a given $n,a$ regardless of which tests succeed.
\begin{itemize}
\item Recompute $n=k+1$, set $s=n+a$ and compute $3k$.
Form $3^n$ from one by $n$ multiplications. Two shifts and a
quotient give \eqref{eq:guess}. This costs $n+6$ operations.
\item Starting with $(v,j)=(z_s,0)$, repeat $s$ times the update
\[
 b=v\bmod2,\qquad (v,j)\ \longleftarrow\
       \bigl(((2b+1)v+b)/2,\ j+b\bigr).
\]
Each update uses seven operations and gives the next shortcut
value and the number of odd inputs so far.
\item Compute $3n$, $3n-s$, $3^n z_s$ and its shift, even on
rejection. Recompute $8r$, take the parity of $z_s$, and use
three equality selections for $j=n$, $v=y$ and $z_s\bmod2=1$,
each with fallback $8r$. Take the minimum with the running value.
This costs ten operations.
\end{itemize}
The cost at stage $n$ is
\[
  3+\sum_{a=0}^{2n-1}\bigl(16+n+7(n+a)\bigr)
     =3+25n+30n^2 .
\]
Summing over $1\le n\le N$ gives \eqref{eq:count}.

For the sizes, $r\le2^{3k}y$, the numerator of \eqref{eq:guess}
is at most $2^{6n}y$ and the denominator at most $2^{5n}$.
Even a rejected candidate satisfies $z_s\le2^s y$ and
$T^jz_s\le2^j z_s\le2^{6n}y$ for $j\le s$. The numerator before
division by two in a shortcut update is at most $4\cdot2^{6n}y$.
The odd count is at most $s$, and the shifted price before testing
is at most $3^n2^{3n}y\le 2^{5n}y$. Hence every primitive result
is at most $2^{6N+2}y$, proving the binary length bound.
\end{proof}

\begin{corollary}[An integer comparison]\label{cor:integer}
Given $x=m_n$, compute $y=U^{n+1}x$ and $s=S_{n+1}(x)$. Then
\begin{equation}\label{eq:vetotest}
   m_{n+1}>m_n\quad\Longleftrightarrow\quad
    2^s p_n(y)\le 3^{n+1}x\,2^{3n}.
\end{equation}
\end{corollary}
\begin{proof}
Substitute \eqref{eq:scaled} into
$y-H_n(y)\le G_{n+1}(x)x$. This is exactly the shorter witness
condition of Proposition~\ref{prop:short}.
\end{proof}

Thus an increase of the known minimum can be recognized by one
additional row. For the maximum one can compare the rational
numbers $8p_{n-1}/p_n$ across the two layers. In either case the
finite tests of Theorem~\ref{thm:extrema} are exact. The cost bound
of Theorem~\ref{thm:row} concerns one endpoint. A complete layer has
$3^n$ endpoints, and we have given no bound for the waiting time
until the next strict change. In particular these equivalences leave
the conjecture open.

\section*{Formal verification and reproducibility}

The Lean~4 project covers the 29 numbered results in
Sections~\ref{sec:results}--\ref{sec:algorithm}. A single result
may use several Lean theorems. The project imports the elementary
parity and word code of \cite{residues} and the inverse histories,
table and periodicity of \cite{records}. No external mathematical
theorem is left as a hypothesis. In particular, the two Diophantine
inputs to the digit estimates in those projects are not needed.

In the namespace \texttt{Collatz.Histories}, the theorem
\texttt{component\_recovery} combines the mass and array limits
with the formulas for the two kinds of components.
The declarations \texttt{support\_stable} and \texttt{array\_error}
give the support assertion and \eqref{eq:misplaced}.
For a requested pair $t$, the program \texttt{fromColumns}
reads two integer vectors of lengths $3^{n-1}$ and $3^n$.
It returns the numerator and denominator in \eqref{eq:block}.
The theorem \texttt{finite\_column\_recovery} proves convergence
in $\ell^1$ for the logarithms of the resulting ratios.

For Proposition~\ref{prop:tails}, \texttt{tail\_max} gives both
a sum over phases and a greatest element among the actual orbit
energies. The equivalence for attainment on the whole component is
\texttt{attained\_iff\_first}. For Theorem~\ref{thm:rotation},
\texttt{checkTurn} takes the given cycle, the depth and the current
price function. The declaration \texttt{checkTurn\_stops} proves
that the test eventually succeeds on every given cycle.
The theorem \texttt{turnStarts\_exact} identifies the resulting list
of winners, computed from two successive price functions.
Each of \texttt{integer\_rises} and \texttt{rational\_drops}
equates the conjecture for all positive integers with arbitrarily
late true values of an executable test.

In Lemma~\ref{lem:moment} Lean writes $b^{3/2}=b\sqrt b$ and uses
a polynomial inequality in place of H\"older's inequality.
For Proposition~\ref{prop:sum} it compares finite sums of atoms
with sums over finite phase intervals before passing to full sums.
For Theorem~\ref{thm:row}, \texttt{counted\_solver} verifies the
output of \texttt{countedRow}, the operation count \eqref{eq:count}
and the bit bound. Compiled running times are outside the
formalization.

The project uses Lean~4.36.0 and Mathlib~v4.36.0.
The file \texttt{verification.md} links each numbered result to
its proofs. Build and audit commands are in \texttt{README.md}.
The audit permits only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. Separate checks examine types and definitions
because axiom lists omit hypotheses passed as arguments. Matching
formal statements to the paper still requires human judgment.
Python scripts independently reproduce finite tables by inverse
recursion and forward enumeration and check the Lean output.

\section*{Use of artificial intelligence}
Yakun Wang initiated and directed this project and provided feedback throughout. Drawing inspiration from the constructions of the hyperreal and surreal numbers, the author proposed retaining information about the history of an integer under Collatz iteration. He also proposed exploring the definition of energy in terms of collections of trajectories and the construction of competing histories by redistributing divisions by two while preserving the endpoint.

The framework of optimal inverse histories and some of the main results emerged through iterative discussions between the author and OpenAI's GPT-6.2 and GPT-6.3 models. The models substantially developed these ideas, worked out and drafted the mathematical proofs, formalized the results in Lean, and prepared and revised the manuscript. All numbered mathematical results have been formally verified in Lean. The author has not independently checked every step of the informal proofs.

\end{document}